\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={An abelian quadratically saturated infinite word},
  pdfauthor={Peter Graham}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Par}{Par}
\DeclareMathOperator{\card}{card}
\title{An abelian quadratically saturated infinite word}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 11, 2026}

\begin{document}
\maketitle
\begin{abstract}
A factor of a word is a block of consecutive letters, and its Parikh
vector records how often each letter occurs in it. An infinite word is
abelian \(n^2\)-saturated if, for some constant \(C>0\) and every \(n\),
each factor of length \(n\) has at least \(Cn^2\) factors with pairwise
different Parikh vectors. Avgustinovich, Cassaigne, Karhum\"aki,
Puzynina, and Saarela proved that no binary infinite word has this
property, while for every \(\varepsilon>0\) some binary infinite word is
abelian \(n^{2-\varepsilon}\)-saturated. Fici and Puzynina's survey
asks, as Problem~99, whether abelian \(n^2\)-saturated infinite words
exist over alphabets of cardinality more than two. We construct one over
1,025 letters: for every \(n\), every factor of length \(n\) has at
least \(n^2/(16\cdot 2^{1024}+68)\) nonempty factors with pairwise
different Parikh vectors. The word is a limit of periodic words at
doubly exponentially growing scales. At each scale a counting argument
chooses letters so that equal-length blocks at moderate distances have
different Parikh vectors, and a bound on the number of pairs of factors
with equal Parikh vectors then gives the count in every window. Lean
checks the theorem from the definitions. The question remains open for
every alphabet with between three and 1,024 letters, including the
three-letter case.

This work has not yet been reviewed by experts. The proofs, Lean
formalization, and text were produced by AI models from OpenAI and
Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}

Let \(\mathbb N=\{0,1,2,\ldots\}\). An infinite word over a finite
alphabet \(\Sigma\) is a map \(w\colon\mathbb N\to\Sigma\), and a factor
of \(w\) is a block \(w(i)w(i+1)\cdots w(i+d-1)\) of consecutive letters.
Its Parikh vector \(\Par_w(i,d)\in\mathbb N^\Sigma\) records, for each
letter, how often the letter occurs in the factor. Two factors are
abelian equivalent when they have the same Parikh vector. For the
window \([a,a+n)\), let
\[
 S_w(a,n)=
 \card\{\,\Par_w(a+i,d): 0\le i<n,\ 1\le d\le n-i\,\}
\]
be the number of different Parikh vectors of its nonempty factors.
Following \cite[Section 9.3, arXiv v2]{FP} (the notion is defined in
\cite[Section 2]{ACKPS}), \(w\) is abelian \(n^2\)-saturated if there is
a constant \(C>0\) such that every factor of length \(n\) has at least
\(Cn^2\) abelian nonequivalent factors. Since a window of length \(n\)
has \(n(n+1)/2\) nonempty factors and one empty factor, this means that
\(S_w(a,n)\) is at least a fixed positive multiple of \(n^2\).

\begin{theorem}\label{thm:main}
There exists a word \(w\colon\mathbb N\to\{0,\ldots,1024\}\) such that
for all \(a,n\in\mathbb N\),
\[
 S_w(a,n)\ge \frac{n^2}{16\cdot2^{1024}+68}.
\]
\end{theorem}

Avgustinovich et al.\ settled the binary case in
\cite[Section 4]{ACKPS}; Fici and Puzynina record the result as
\cite[Theorem 98, arXiv v2]{FP}: ``A binary infinite word cannot be abelian
\(n^2\)-saturated, but, for any \(\varepsilon>0\), there exist abelian
\(n^{2-\varepsilon}\)-saturated binary infinite words.'' The survey then
asks \cite[Problem 99, arXiv v2]{FP}: ``Do there exist abelian \(n^2\)-saturated
infinite words over alphabets of cardinality more than 2?''
Theorem~\ref{thm:main} answers this question positively, with the bound
holding for every \(n\).

A word over an alphabet is also a word over every larger alphabet, so
Theorem~\ref{thm:main} gives such words over every alphabet with at
least 1,025 letters. It does not settle smaller alphabets. Avgustinovich
et al.\ leave the alphabets with more than two letters open in
\cite[Section 6]{ACKPS}. Whether an abelian \(n^2\)-saturated infinite
word exists over three letters, or over any alphabet with between three
and 1,024 letters, remains open.

The prefix Parikh vectors \(\Par_w(a,t)\), \(0\le t\le n\), form a path
with unit steps in \(\mathbb Z^\Sigma\), and \(S_w(a,n)\) counts the
different displacements \(\Par_w(a,t)-\Par_w(a,s)\) with \(s<t\).
Recent papers study unit-step lattice paths with no three collinear
vertices: Korsky \cite[Theorem 1.1, arXiv v1]{Korsky}, Shallit
\cite[Theorem 5, arXiv v2]{Shallit}, and Cambie, Kalviainen, and Shallit
\cite[Theorem 3 and Corollary 5, arXiv v1]{CKS}; the second version of
\cite{Shallit} notes that its results are superseded by those of
\cite{CKS}. A
collinear triple arises, for instance, from two adjacent abelian
equivalent factors. Excluding collinear triples does not exclude repeated
displacements in general: two equal displacements with four distinct
endpoints form opposite sides of a parallelogram, which contains no
collinear triple. Such paths therefore need not give abelian
\(n^2\)-saturated words.

\paragraph{Outline of the proof.} Section~\ref{sec:energy} shows that it
suffices to separate equal-length blocks at moderate distances: if two
blocks of length \(d\ge D\) whose starts differ by between \(d\) and
\(d^4\) never have the same Parikh vector, then every window of length
\(n\) has at most \((4D+17)n^2\) ordered pairs of nonempty factors with
the same Parikh vector, and the Cauchy--Schwarz inequality gives
\(S_w(a,n)\ge n^2/(16D+68)\). The reduction uses that exchanging the
length of two equal-length factors with the distance between their
starts preserves abelian equivalence. Section~\ref{sec:scale} builds a
periodic word that separates the blocks with lengths in one range
\([T^{16},T^{64})\). Sparse sites receive random letters, one residue
class for each nonzero letter, so that two such blocks differ in the
count of some letter by more than the number \(B\) of positions kept free
for later scales. Changing the letters at these free positions therefore
cannot make the two counts equal. Section~\ref{sec:limit} chains the
scales into one infinite word, and Section~\ref{sec:lean} describes the
Lean proof.

\section{From separation to many factors}\label{sec:energy}

Let \(D\ge1\) be an integer. Call a word \(w\) separated above \(D\) if
\begin{equation}\label{eq:sep}
 \Par_w(i,d)\ne\Par_w(i+k,d)
 \qquad\text{for all } i\in\mathbb N \text{ and } D\le d\le k\le d^4.
\end{equation}

\begin{lemma}\label{lem:energy}
Let \(w\) be separated above \(D\), and let \(a,n\in\mathbb N\). For each
vector \(v\), let \(m_v\) be the number of nonempty factors
\(w(a+i)\cdots w(a+i+d-1)\) with \(i+d\le n\) and Parikh vector \(v\).
Then \(\sum_v m_v^2\le(4D+17)n^2\).
\end{lemma}

\begin{proof}
The sum \(\sum_v m_v^2\) counts ordered pairs of nonempty factors of the
window with the same Parikh vector. Write \(\Par(i,d)=\Par_w(a+i,d)\)
and \(P_t=\Par_w(a,t)\), so that \(\Par(i,d)=P_{i+d}-P_i\). The pairs of
a factor with itself number at most \(n(n+1)/2\le n^2\).

Two factors with the same Parikh vector have the same length \(\ell\),
the sum of the entries. If they are distinct, their starts differ;
write them in increasing order as \(i\) and \(i+k\) with \(k\ge1\). The
equality \(P_{i+\ell}-P_i=P_{i+k+\ell}-P_{i+k}\) is equivalent to
\[
 P_{i+k}-P_i=P_{i+k+\ell}-P_{i+\ell},
\]
that is, to \(\Par(i,k)=\Par(i+\ell,k)\). Thus exchanging \(k\) and
\(\ell\) preserves the equality. Put \(d=\min(k,\ell)\) and
\(j=i+\max(k,\ell)\). Then
\[
 j\ge i+d,\qquad \Par(i,d)=\Par(j,d),
\]
and \(i,j,d<n\) because \(i+k+\ell\le n\). The triple \((d,i,j)\)
together with two binary choices recovers the ordered pair: one choice
records whether \(k\le\ell\), and the other records which of the two
factors comes first in the ordered pair. Hence the ordered pairs of
distinct factors number at most four times the number of triples
\((d,i,j)\in[0,n)^3\) with \(j\ge i+d\) and \(\Par(i,d)=\Par(j,d)\).

There are at most \(Dn^2\) such triples with \(d<D\). Fix \(d\ge D\) and
\(i\), and call \(j\) eligible if \((d,i,j)\) is such a triple. If
\(n\le d^4\), every eligible \(j\) would satisfy \(d\le j-i<d^4\),
which \eqref{eq:sep} forbids; so there is none. If \(n>d^4\), divide
\([0,n)\) into consecutive intervals of length \(d^4\) (the last one
possibly shorter). Two eligible \(j<j'\) in the same interval satisfy
\(\Par(j,d)=\Par(j',d)\) and \(j'-j<d^4\), so \eqref{eq:sep} gives
\(j'-j<d\). Each interval therefore contains at most \(d\) eligible
values. Since \(n>d^4\), there are at most
\(\lfloor n/d^4\rfloor+1\le 2n/d^4\) intervals, and so at most
\(2n/d^3\) eligible \(j\). Summing over the \(n\) values of \(i\) and
over \(d\ge D\), and using
\(\sum_{d\ge1}d^{-3}\le1+\sum_{d\ge2}\frac1{d(d-1)}=2\), gives at most
\(4n^2\) triples with \(d\ge D\).

The distinct pairs number at most \(4(D+4)n^2\), and adding the pairs of
a factor with itself gives \((4D+17)n^2\).
\end{proof}

\begin{corollary}\label{cor:count}
If \(w\) is separated above \(D\), then
\(S_w(a,n)\ge n^2/(16D+68)\) for all \(a,n\in\mathbb N\).
\end{corollary}

\begin{proof}
For \(n=0\) the bound is zero. For \(n\ge1\), the window has
\(\sum_v m_v=n(n+1)/2\ge n^2/2\) nonempty factors, and \(S_w(a,n)\) is
the number of \(v\) with \(m_v>0\). The Cauchy--Schwarz inequality and
Lemma~\ref{lem:energy} give
\[
 \frac{n^4}{4}\le\Bigl(\sum_v m_v\Bigr)^2
 \le S_w(a,n)\sum_v m_v^2
 \le S_w(a,n)(4D+17)n^2. \qedhere
\]
\end{proof}

\section{A periodic extension at one scale}\label{sec:scale}

A word \(v\) has period \(Q\) if \(v(t+Q)=v(t)\) for all \(t\).

\begin{lemma}\label{lem:scale}
Let \(T\ge2048\) be an integer divisible by \(2048\), and put
\[
 h=T^{12},\qquad H=T^{48},\qquad P=4T^{256}.
\]
Let \(v\colon\mathbb N\to\{0,\ldots,1024\}\) have period \(4T^{64}\).
There is a word \(v'\colon\mathbb N\to\{0,\ldots,1024\}\) of period
\(P\) such that
\begin{enumerate}
\item \(v'(t)=v(t)\) whenever \(h\nmid t\);
\item \(v'(t)=0\) whenever \(H\mid t\);
\item every word \(u\) with \(u(t)=v'(t)\) whenever \(H\nmid t\)
satisfies \(\Par_u(a,d)\ne\Par_u(a+k,d)\) for all \(a\in\mathbb N\),
\(T^{16}\le d<T^{64}\) and \(d\le k\le d^4\).
\end{enumerate}
\end{lemma}

We call the multiples of \(H\) the reserve: they are the positions left
free for later scales. The multiples of \(h\) are the sites that this
scale may change, and \(P\) is the new period.

\begin{proof}
For each nonzero letter \(c\in\{1,\ldots,1024\}\), the sites
\(t\equiv(2c-1)h\pmod{2048h}\) are allocated to \(c\). These residue
classes are the odd multiples of \(h\) modulo \(2048h\). For each residue
modulo \(P\) of an allocated site, make an independent fair choice
between \(c\) and \(0\), and give every allocated site with that residue
the chosen letter. Give the even multiples of \(h\) the letter \(0\),
and keep \(v'(t)=v(t)\) when \(h\nmid t\). Since \(2048\mid T\), the
period \(P\) is divisible by \(2048h\) and by the old period
\(4T^{64}\), so \(v'\) has period \(P\). Property 1 holds by
construction. Since \(T\) is even, \(2h\mid H\), so the multiples of
\(H\) are even multiples of \(h\), and property 2 holds.

Fix \(a\), \(d\) and \(k\) with \(T^{16}\le d<T^{64}\) and
\(d\le k\le d^4\), and consider the blocks \([a,a+d)\) and
\([a+k,a+k+d)\). They are disjoint because \(k\ge d\). They lie in
\([a,a+k+d)\), which has length \(k+d\le d^4+d<P\), so their positions
are distinct modulo \(P\). Put \(B=\lfloor d/H\rfloor+1\), an upper bound
for the number of multiples of \(H\) in a block of length \(d\). Call
the pair bad if, for every nonzero letter \(c\), the numbers of
occurrences of \(c\) in the two blocks of \(v'\) differ by at most \(B\)
in absolute value.

Every \(2048h\) consecutive positions contain exactly one site allocated
to each nonzero letter \(c\). Let \(s_c\) be the number of sites
allocated to \(c\) in the first block. Since
\(d\ge T^{16}\ge4096h\),
\[
 s_c\ge\Bigl\lfloor\frac{d}{2048h}\Bigr\rfloor\ge\frac{d}{4096h}.
\]
Condition on all choices except those for the residues of the allocated
sites in the first block. These residues occur nowhere else in the two
blocks. For each \(c\), the difference between the counts of \(c\) in
the two blocks is then a constant plus a \(\mathrm{Bin}(s_c,1/2)\)
variable, and these variables are independent for different \(c\). By
Lemma~\ref{lem:binomial} (Appendix~\ref{app:binomial}), each value has
probability at most \(2/\sqrt{s_c}\), so the difference for \(c\) lies
in \([-B,B]\) with probability at most \(2(2B+1)/\sqrt{s_c}\).

We check that \(2(2B+1)/\sqrt{s_c}\le1/T\), that is,
\((2(2B+1)T)^2\le s_c\); it suffices to show
\((2(2B+1)T)^2\le d/(4096h)\). If \(d\le H\), then \(B\le2\) and
\[
 (2(2B+1)T)^2\le144\,T^2\le\frac{T^{4}}{4096}=\frac{T^{16}}{4096h}
 \le\frac{d}{4096h},
\]
because \(144\cdot4096\le T^2\). If \(d>H\), then \(2B+1\le5d/H\), so
\(2(2B+1)T\le12Td/H\), and it suffices that
\(144\cdot4096\,T^2hd\le H^2\), that is,
\(144\cdot4096\,T^{14}d\le T^{96}\). This holds because
\(144\cdot4096\le T^2\) and \(d<T^{64}\).

Multiplying over the 1,024 nonzero letters, the pair is bad with
probability at most \(T^{-1024}\), for every value of the conditioned
choices. Since \(v'\) has period \(P\), it suffices to consider \(a\)
modulo \(P\). With fewer than \(T^{64}\) values of \(d\) and fewer than
\(T^{256}\) values of \(k\), there are at most
\(P\cdot T^{64}\cdot T^{256}=4T^{576}\) pairs, and by the union bound
some bad pair occurs with probability at most \(4T^{-448}<1\). Fix
choices with no bad pair.

For property 3, let \(u\) agree with \(v'\) off the reserve. Each block
contains at most \(B\) positions of the reserve, and \(v'\) is \(0\) on
all of them. For a nonzero letter \(c\), passing from \(v'\) to \(u\)
therefore increases the count of \(c\) in each block by an amount
between \(0\) and \(B\). Since the pair is not bad, some nonzero \(c\)
has counts in \(v'\) differing by more than \(B\), and the counts in
\(u\) still differ. Hence \(\Par_u(a,d)\ne\Par_u(a+k,d)\).
\end{proof}

\section{Passing to the infinite word}\label{sec:limit}

Let \(T_0=2^{64}\) and \(T_{j+1}=T_j^4\) for \(j=0,1,2,\ldots\). Each
\(T_j\) is a power of two at least \(2048\). Write \(h_j=T_j^{12}\) and
\(H_j=T_j^{48}\). The identities
\[
 T_j^{48}=T_{j+1}^{12},\qquad T_j^{64}=T_{j+1}^{16},\qquad
 4T_j^{256}=4T_{j+1}^{64}
\]
match each scale to the next: the reserve \(H_j\mathbb N\) of stage
\(j\) is the set \(h_{j+1}\mathbb N\) of sites of stage \(j+1\), the
length range \([T_j^{16},T_j^{64})\) of stage \(j\) ends where that of
stage \(j+1\) begins, and the period produced at stage \(j\) is the
period Lemma~\ref{lem:scale} requires at stage \(j+1\).

Let \(u_0\) be the all-zero word, which has period \(4T_0^{64}\). Given
\(u_j\) with period \(4T_j^{64}\), let \(u_{j+1}\) be the word \(v'\) of
Lemma~\ref{lem:scale} with \(T=T_j\) and \(v=u_j\). Then \(u_{j+1}\) has
period \(4T_{j+1}^{64}\), agrees with \(u_j\) off \(h_j\mathbb N\), and
is \(0\) on \(h_{j+1}\mathbb N\).

Since \(h_j\mid h_{j'}\) for \(j\le j'\), a position \(t\) not divisible
by \(h_{j+1}\) satisfies \(u_{m+1}(t)=u_m(t)\) for all \(m\ge j+1\).
Every \(t\ge1\) is not divisible by \(h_j\) once \(h_j>t\), so the
sequence \(u_j(t)\) is eventually constant. Let \(u(t)\) be its final
value, and let \(u(0)=0\); every \(u_j\) is \(0\) at position \(0\).
Then \(u\) agrees with \(u_{j+1}\) at every position not divisible by
\(H_j=h_{j+1}\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By property 3 of Lemma~\ref{lem:scale} at stage \(j\), applied to the
word \(u\), the word \(u\) satisfies \eqref{eq:sep} for all \(d\) with
\(T_j^{16}\le d<T_{j+1}^{16}\). These ranges, for \(j=0,1,2,\ldots\),
cover all integers \(d\ge T_0^{16}=2^{1024}\). Hence \(u\) is separated
above \(2^{1024}\). Define \(w(n)=u(n+1)\), as in the formal proof.
Since \(\Par_w(i,d)=\Par_u(i+1,d)\), the word \(w\) is also separated
above \(2^{1024}\). Corollary~\ref{cor:count} with \(D=2^{1024}\)
gives \(S_w(a,n)\ge n^2/(16\cdot2^{1024}+68)\).
\end{proof}

\section{Formal verification}\label{sec:lean}

The Lean development checks Theorem~\ref{thm:main} from the definitions,
with Lean~4.34.0 and the Mathlib library. In Lean, \(\mathrm{Fin}\,k\)
is the set \(\{0,\ldots,k-1\}\). The file \texttt{Challenge.lean}
contains the definitions. For a word
\(w\colon\mathbb N\to\mathrm{Fin}\,k\), \texttt{parikh w i d} sends each
letter \(c\) to the number of occurrences of \(c\) in
\(w(i),\ldots,w(i+d-1)\), which is \(\Par_w(i,d)\). The finite set
\texttt{windowVectors w a n} consists of the vectors
\texttt{parikh w (a+i) d} with \(1\le d\) and \(i+d\le n\), so its
cardinality is \(S_w(a,n)\). The predicate
\texttt{QuadraticallySaturated w} asks for a natural number \(K>0\) with
\(n^2\le K\cdot S_w(a,n)\) for all \(a,n\); this is abelian
\(n^2\)-saturation with \(C=1/K\), stated with natural numbers. The file
\texttt{Audit.lean} proves, in the namespace
\texttt{AbelianSaturation},
\begin{align*}
&\texttt{exists\_word\_bound}\colon\ \exists\, w\colon\mathbb N\to\mathrm{Fin}\,1025,\
 \forall a\,n,\ n^2\le(16\cdot2^{1024}+68)\,S_w(a,n),\\
&\texttt{exists\_quadraticallySaturated}\colon\ \exists\, w\colon\mathbb N\to\mathrm{Fin}\,1025,\
 \texttt{QuadraticallySaturated}\ w.
\end{align*}
The first is Theorem~\ref{thm:main}. The second is the existence asked in
Problem~99, with the bound required for every \(n\).

The proof follows Sections~\ref{sec:energy}--\ref{sec:limit}:
Lemma~\ref{lem:energy} and Corollary~\ref{cor:count}, the binomial bound
of Lemma~\ref{lem:binomial}, Lemma~\ref{lem:scale} proved by counting
choices, and the limit word. When the project is built, Lean checks
that both final theorems depend only on its standard axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound},
and the build fails otherwise.

\paragraph{Reproduction.} In the accompanying Lean project, running
\texttt{lake exe cache get} followed by \texttt{lake build} checks the
proofs and the axiom dependencies. Lake comes with Lean's toolchain
manager Elan.

\begin{appendices}
\section{The binomial bound}\label{app:binomial}

\begin{lemma}\label{lem:binomial}
For a positive integer \(s\) and \(Y\sim\mathrm{Bin}(s,1/2)\),
every atom of \(Y\) has probability at most \(2/\sqrt{s}\).
\end{lemma}

\begin{proof}
Set \(p_m=4^{-m}\binom{2m}{m}\). The maximum point probability for
\(s=2m\) is \(p_m\), attained at \(m\), and
\(p_{m+1}/p_m=(2m+1)/(2m+2)\).
The inequality
\[
 (2m+1)^2(m+2)\le(2m+2)^2(m+1)
\]
follows by expansion, since the right-hand side exceeds the left by
\(3m+2\).
Induction from \(p_0=1\) gives \(p_m^2(m+1)\le1\).
For \(s=2m+1\), conditioning on the last trial bounds each atom by
\(p_m\), the maximum for \(2m\) trials. In both cases
\(1/\sqrt{m+1}\le2/\sqrt{s}\).
\end{proof}
\end{appendices}

\end{document}